\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=28mm,right=28mm,top=25.5mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr}
\usepackage{xcolor}
\definecolor{link}{RGB}{19,67,103}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Boolean degree one on matrix spaces and rank parity modulo five over F4},
 pdfauthor={Luca Pezzullo},pdfsubject={Algebraic combinatorics},
 pdfkeywords={bilinear forms scheme, Boolean degree one, rank parity, Fourier analysis, finite fields}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\wh}{\widehat}

\newcommand{\Lr}{\mathcal L_{\R}}
\newcommand{\Lf}{\mathcal L_5}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\dd}{\deg_{\mathrm{rk}}}
\newcommand{\gb}[3]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{#3}}
\newcommand{\ev}{\mathbf e}
\newcommand{\dlt}{\delta_0}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Boolean degree one on matrix spaces\\[4pt]
and rank parity modulo five over \(\F_4\)\par}
\vspace{11pt}
{\large Luca Pezzullo\par}
\vspace{4pt}
\textit{University of Padova, Italy}\\[1pt]
\href{mailto:luca.pezzullo@unipd.it}{\texttt{luca.pezzullo@unipd.it}}\\[3pt]
31 December 2026
\end{center}
\begingroup\small
\noindent\textit{Preface on the use of AI.}
This work was developed with extensive use of OpenAI ChatGPT. The system contributed to finding the constructions, developing and checking the proofs, searching the literature, designing, implementing and running the computations, and drafting, translating and revising the manuscript.
\par\medskip
\noindent\textbf{Abstract.}
A matrix function has degree at most one if it is a sum of terms \(g_x(Mx)\). For every even \(q>2\) and all matrix sizes with both dimensions at least two, we give Boolean counterexamples to Filmus and Ihringer's Conjecture~6.1 (arXiv:1801.06034v4). Four nonconstant Fourier modes are necessary and sufficient. We classify the minimizers, determine their distance \(1/4\) from the proposed family and show that none extends to a Boolean degree-one function on the Grassmann graph. For odd \(q\), failure in unbounded dimensions already follows by lifting Filmus and Ihringer's two-dimensional example. We also classify the Boolean functions on matrices over \(\F_4\) of degree at most one modulo five whose real degree exceeds one. They are the even-rank indicators on affine blocks and their complements, with both block dimensions at least two. This classification uses one finite check. Over any \(\F_q\), the nonzero ratios of Boolean classes modulo the real degree-one space are precisely the nonzero rationals with reduced numerator and denominator at most \(q+1\) in absolute value.
\par\endgroup

\section{Introduction}
Let \(V=\F_q^n\), \(W=\F_q^m\) and \(\mathcal M=\Hom(V,W)\), with \(m,n\ge2\).
A single observation of a matrix \(M\) returns \(Mx\) for one fixed \(x\ne0\).
Over a coefficient field \(E\), consider the space
\[
 \mathcal L_E=\operatorname{span}_E
 \{\one_{\{Mx=y\}}:0\ne x\in V,\ y\in W\}.
\]
It contains the constants. We call its members functions of \emph{degree at most one} in the bilinear forms scheme. A Boolean function takes values in \(\{0,1\}\). We ask which Boolean functions belong to this space after a change of coefficients, and which pairs of Boolean functions become proportional in the quotient by \(\Lr\).

For \(q=4\) write \(\Lf=\mathcal L_{\F_5}\). By an affine block we mean
\[
 B(M)=P M|_D-C,\qquad
 D\le V,\quad P:W\longrightarrow W/N,\quad C\in\Hom(D,W/N),
\]
where \(P\) is the quotient map for \(N\le W\). Write \(d=\dim D\), \(k=\dim(W/N)\), and let \(\ev(X)=\one_{\{\rk X\ {\rm even}\}}\). All ranks of maps between finite spaces are taken over the underlying finite field.

\begin{theorem}[Change of coefficients]\label{th:class}
For \(q=4\), a Boolean function \(J\) belongs to \(\Lf\) and lies outside \(\Lr\) if and only if
\begin{equation}\label{eq:block}
 J=\ev\circ B\quad\text{or}\quad J=1-\ev\circ B,\qquad d,k\ge2 .
\end{equation}
The data \(D,N,C\) and the choice of complement are unique. The real Fourier degree is exactly \(\min(d,k)\).
\end{theorem}

We call the functions in \eqref{eq:block} \emph{exceptional}. For instance, on a square of order two, put \(n_0(M)=|\PP(\ker M)|\), counting one-dimensional subspaces. Checking the three ranks gives
\begin{equation}\label{eq:toy}
 \ev(M)=1-n_0(M)+(q+1)\dlt(M),\qquad \dlt=\one_{\{M=0\}} .
\end{equation}
Here \(n_0\) is a sum of single observations. The term containing \(\dlt\) disappears when \(q=4\) and coefficients are reduced modulo five. The content of Theorem~\ref{th:class} is that the same mechanism, on a suitable block, accounts for every exception in arbitrary dimensions.

\begin{theorem}[Real ratios]\label{th:ratios}
For every prime power \(q\), there exist Boolean \(H,J\notin\Lr\) with
\begin{equation}\label{eq:ratio}
                       H-\lambda J\in\Lr
\end{equation}
for a prescribed real \(\lambda\ne0\) if and only if \(|\lambda|=b/a\) for coprime positive integers \(a,b\le q+1\).

If \(J\) is prescribed by \eqref{eq:block} over \(\F_q\), the possible absolute values in \eqref{eq:ratio} are exactly
\[
 \begin{cases}
  1/(q+1),\,2/(q+1),\,\ldots,\,1,&\min(d,k)=2,\\
  1,&\min(d,k)\ge3 .
 \end{cases}
\]
\end{theorem}

In particular the hypotheses \(5H-bJ\in\Lr\) and \(1\le b\le4\) over \(\F_4\) force both degrees to be at most two. The bound is attained for each \(b\). Section~\ref{sec:app} translates this conclusion into a dimension bound for a family of binary measurement matrices. Theorem~\ref{th:ratios} itself is independent of the finite check in Theorem~\ref{th:class}.

\paragraph{The real degree-one space.}
To understand what the change of coefficients adds, one must distinguish two classes already over the reals. In the graph model \(M\mapsto\{(x,Mx):x\in V\}\), a natural description uses disjoint point events with a common input direction and hyperplane events with a common output covector direction, up to complementation. Filmus and Ihringer conjectured that this gives all Boolean members of \(\Lr\) for sufficiently large \(m+n\) at fixed \(q\)~\cite[Conjecture~6.1, v4]{FI}. We use their corrected formulation.

\begin{theorem}[Four characters]\label{th:four}
Let \(q=2^e\), \(e\ge2\), and \(m,n\ge2\). There are Boolean functions \(f\in\Lr\) outside the proposed family. The least possible number of nonconstant Fourier modes of such an \(f\) is four. Every minimizer factors through a \(2\times2\) block. Their number is
\begin{equation}\label{eq:counts}
 8\gb{n}{2}{q}\gb{m}{2}{q}\binom{q+1}{4}q(q^2-1)(q-1),
\end{equation}
where the square brackets are Gaussian coefficients.
\end{theorem}

Each minimizer disagrees with every Boolean function of a fixed pair \((Mx,hM)\) on at least a quarter of all matrices. We determine all closest members of the proposed family. We also give a necessary condition for extension to the Grassmann graph which rules out every minimizer. For odd \(q\), the example in \cite[Theorem~6.4, v4]{FI} already implies a negative answer in unbounded dimensions by a block pullback. We make no assertion about the conjecture at \(q=2\).

\paragraph{Context and proof structure.}
Delsarte~\cite{Del} developed the association scheme of bilinear forms. For the degree-one problem see \cite[\S6]{FI} and \cite[preprint, \S6.2.1]{Ihr}. Guo~\cite[preprint, Theorem~2.10]{Guo} relates the incidence space, eigenspaces and switching sets for Cameron--Liebler sets in this graph. The matrix model also appears in recent work on the Grassmann graph~\cite[\S2.4]{FInew}.

We first treat the real obstruction. The ratio theorem uses a pair of small sets with identical single observations, related to the minimum-support problem studied by Sotnikova~\cite{Sot}. We then compute the spectrum of rank parity, prove a local lemma in order two and show how it forces a single affine block. No classification of all real Boolean degree-one functions is used.

\section{Fourier support and the real obstruction}\label{sec:four}
Fix a nontrivial additive character \(\psi\) of \(K=\F_q\). For \(A:W\to V\) write
\[
  \chi_A(M)=\psi(\tr(AM)),\qquad
  \wh f(A)=q^{-mn}\sum_{M\in\mathcal M} f(M)\overline{\chi_A(M)} .
\]
The trace pairing is nondegenerate. Orthogonality gives a basis of characters, and the \emph{Fourier degree} \(\dd f\) is the largest rank in the support, with degree zero for the zero function. Products have degree at most the sum of the degrees. For even \(q\) take \(\psi(t)=(-1)^{\Tr_{K/\F_2}(t)}\). For \(q=4\) the same orthogonality identities hold over \(\F_5\), since all signs are integral and all averaging denominators are powers of two. Reduction of a real identity modulo five below always concerns dyadic rationals.

An index is active if its Fourier coefficient is nonzero. An index of rank one has the form \(xh:w\mapsto xh(w)\) with \(x\in V\setminus\{0\}\), \(h\in W^*\setminus\{0\}\). Its character depends only on \(Mx\). Conversely, a function of \(Mx\) has Fourier support among those \(xh\), including \(h=0\). Thus \(\mathcal L_E\) is exactly the space of functions of degree at most one for the coefficients used here. For \(E=\R\), the conjugate pairs recombine over \(\R\). In fact, fixing a representative of every line in \(V\), we have the unique centered decomposition
\begin{equation}\label{eq:profile}
 f(M)=\E f+\sum_{[x]\in\PP(V)} f_x(Mx),\qquad
 f_x(y)=\E[f(M)\mid Mx=y]-\E f .
\end{equation}
This follows by grouping the nonzero indices by image. A change of basis, a translation or transposition preserves degree. Restriction to a free submatrix cannot increase it, since the dual index is restricted and projected. Conversely, pulling back a function along a surjective affine block preserves degree. The dual injection sends \(A:W/N\to D\) to \(\iota_D A P\), with \(\iota_D:D\hookrightarrow V\), and the translation contributes a nonzero phase.

\subsection{The corrected conjecture and the two observations}
For comparison with \cite[pp.~15--17, v4]{FI}, take \(\ell=m\le n=k\), transposing if necessary. The vertices of \(H_q(\ell,k)\) are the \(n\)-spaces in \(V\oplus W\) disjoint from \(L=0\oplus W\). They are precisely the graphs \(\Gamma_M\) of our matrices. Adjacency means difference of rank one. The rank convention agrees with the graph convention of \cite[\S6]{FI}. Indeed the adjacency eigenvalue of \(\chi_A\), \(r=\rk A\), is
\[
  \frac{1}{q-1}\sum_{u\in W\setminus\{0\}}\ 
    \sum_{\alpha\in V^*\setminus\{0\}}\psi(\alpha Au)
       =\frac{q^{m+n-r}-q^m-q^n+1}{q-1}.
\]
Each rank-one difference \(u\alpha\) occurs \(q-1\) times. The inner sum is \(q^n-1\) if \(Au=0\) and \(-1\) otherwise. These eigenvalues decrease strictly with \(r\), so the constant and first nontrivial eigenspaces together give exactly \(\Lr\) over the reals.

Conjecture~6.1 of \cite{FI} predicts the following family \(\mathcal C\), once \(m+n\) is sufficiently large in terms of \(q\). One may take a union of the following events, or its complement.
\begin{itemize}
\item The graph contains one of a specified set of projective points in a common \((m+1)\)-dimensional vector subspace \(g\supset L\).
\item The graph lies in one of a specified set of hyperplanes all meeting \(L\) in the same \((m-1)\)-space \(G\).
\end{itemize}
No selected point lies in a selected hyperplane. The remark following Theorem~6.4 in v4 corrects the dimension of \(g\) in the journal version.

Points in \(L\) contribute nothing. Fix a representative \(x\) of the line \(g/L\) in \(V\) and a nonzero \(h\in W^*\) with kernel \(G\) in \(W\). The other points are \([(x,y)]\). The hyperplanes have equations \(h(w)=z(v)\) for \((v,w)\in V\oplus W\) and \(z\in V^*\). Their events are respectively \(Mx=y\) and \(hM=z\). Mixed events intersect exactly when \(hy=zx\). Thus every member of \(\mathcal C\) is a Boolean function of one pair \((Mx,hM)\). This necessary condition survives even if we drop nonincidence.

\begin{lemma}[Two observations]\label{lem:cover}
For Boolean \(f\in\Lr\) and fixed \(x,h\ne0\), the following are equivalent.
\begin{enumerate}
\item \(f\) has a description in \(\mathcal C\) using these directions.
\item \(f\) is determined by \((Mx,hM)\).
\item Every nonzero index \(v\lambda\) of \(f\) satisfies
\begin{equation}\label{eq:cross}
                    [v]=[x]\quad\text{or}\quad[\lambda]=[h].
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
The first implication follows from the event description. For the second, if \(v,\lambda\) violate \eqref{eq:cross}, choose \(\alpha\in V^*\) with \(\alpha x=0,\ \alpha v=1\), and \(u\in\ker h\) with \(\lambda u=1\). Translation by \(R=t u\alpha\) fixes both observations but multiplies the character by \(\psi(t)\). Taking \(\psi(t)\ne1\) forces its coefficient to vanish.

Conversely, group the modes in \eqref{eq:cross}, assigning the common modes to either group and keeping conjugates together. This gives
\(f(M)=a(Mx)+b(hM)\) with real functions \(a,b\). A pair \(y,z\) occurs precisely when \(hy=zx\), by completing bases. At each fixed value of that scalar the two arguments range independently. If both summands varied there, their sum would take at least three values. Thus one argument determines \(f\) at each scalar, with either choice allowed on a constant level. Selecting its events of value one gives the required nonincident families, possibly empty.
\end{proof}

\begin{cor}[Lifting]\label{cor:lift}
A Boolean degree-one function outside \(\mathcal C\) stays outside it under pullback by any surjective affine block. Consequently for every odd \(q\) and all \(m,n\ge2\) there is such a function.
\end{cor}
\begin{proof}
The dual injection preserves equality and inequality of both projective directions. A covering pair of lines in the larger spaces would induce one on the block, replacing an unused line by any line there. For odd \(q\) apply this to the restriction of the Bruen--Drudge line class~\cite{BD} in \cite[Example~6.2 and Theorem~6.4, v4]{FI}. The obstruction on the square of order two is theirs.
\end{proof}

For clarity we verify the odd-field argument directly. Let \(Q\) define the elliptic quadric in \(\mathrm{PG}(3,q)\) and let \(\rho\) be the quadratic character with \(\rho(0)=0\). Give each projective point the weight
\[
         w([v])=\tfrac12\one_{\{Q(v)=0\}}+\tfrac1{2q}\rho(Q(v)).
\]
On a nontangent line the character sum is zero. Indeed, diagonalize the binary form as \(a(s^2-dt^2)\), \(ad\ne0\). Counting solutions of \(y^2=s^2-d\) by \((s-y)(s+y)=d\) gives \(\sum_s\rho(s^2-d)=-1\), canceled by the point at infinity. The sum of weights on a line thus selects secants and excludes external lines. On a tangent line it is zero or one according to the square class of its rank-one form. Exactly half the tangents at each contact point are selected, by applying the same zero character sum to the nonsingular binary form on the tangent plane modulo that point. This gives the degree-one line class used above.

Take \(L\) external to the quadric and retain only lines disjoint from \(L\). Every plane \(\pi\) not containing \(L\) has lines of both values avoiding \(p=\pi\cap L\). In a tangent plane at most one of the \(q+1\) tangents through the contact point is lost. In a conic plane there are \(q(q+1)/2\) secants and \(q(q-1)/2\) external lines. At most \((q+1)/2\) of either kind pass through \(p\), by counting the conic points along its pencil. These counts follow by counting pairs of conic points and the \(q+1\) tangents. Thus no hyperplane event can occur on either side.

In any plane \(g\) through \(L\), take a point \(v\) off both \(L\) and the quadric. Through \(v\) there are \(q+1\) tangents (its polar plane cuts a conic), hence \(q(q-1)/2\) secants and \(q(q+1)/2\) external lines by counting the \(q^2+1\) quadric points. Only the lines in \(g\) can meet \(L\). They consume at most \((q+1)/2\) secants and at most \(q+1\) external lines. Both types remain even for \(q=3\). The value therefore cannot be determined by the point of intersection with \(g\).

\subsection{A direct counterexample in even characteristic}
Choose independent \(v_1,v_2\in V\), independent \(\lambda_1,\lambda_2\in W^*\), and independent \(a,b\in K\) over \(\F_2\), where \(q=2^e\), \(e\ge2\). For \(t\in T=\{0,a,b,a+b\}\) put
\[
 x_t=v_1+t v_2,\qquad h_t=\lambda_1+t\lambda_2,\qquad A_t=x_t h_t .
\]
Use signs \(\epsilon_0=\epsilon_a=\epsilon_b=1,\ \epsilon_{a+b}=-1\) and set
\begin{equation}\label{eq:main}
  s(M)=\tfrac12\sum_{t\in T}\epsilon_t(-1)^{\Tr_{K/\F_2}(h_t Mx_t)},
      \qquad f(M)=\tfrac{1+s(M)}2 .
\end{equation}
The sums of \(1,t,t^2\) over \(T\) vanish in \(K\), so \(\sum A_t=0\). The four signed terms before division by two have product \(-1\), hence sum \(2\) or \(-2\). Each term is a function of one \(Mx_t\). Thus \(f\) is Boolean of degree at most one. Each term has mean zero since \(h_t Mx_t\) is uniform and the trace is onto. Indeed the trace polynomial is nonzero of degree \(q/2<q\). In particular \(f\) is balanced. No subfield of order four is required.

For \(q=4\), take the first two coordinate vectors and covectors, \(a=1\), \(b=\omega\), \(\omega^2=\omega+1\). The four dual blocks are
\[
      A_t=\begin{pmatrix}1&t\\ t&t^2\end{pmatrix},\qquad
                   t=0,1,\omega,1+\omega.
\]
In particular \(A_0\ne0\). The input lines are pairwise distinct for all these \(q\), as are the covector lines. By orthogonality the coefficients of \(f\) at these four indices are \(\epsilon_t/4\). A proposed pair can cover at most two of the four frequencies. This proves failure of \eqref{eq:cross}, including when \(m=n\) tends to infinity at fixed \(q\).

\paragraph{A second proof by changing the matrix.}
Fix any pair \(x,h\). Choose \(t\) missed on both sides. As in Lemma~\ref{lem:cover}, take \(\alpha x=hu=0\), \(\alpha x_t=h_tu=1\), and put \(R=\eta u\alpha\) with \(\Tr_{K/\F_2}(\eta)=1\). The observations of \(M\) and \(M+R\) coincide. At least one signed term in \eqref{eq:main} flips and their product is fixed. If all four flip, the value always changes. If two flip, the value changes exactly when these two signs agree. This happens half the time, because the two corresponding input vectors are independent and their images are independent uniform vectors. Translation by \(R\) is a fixed-point-free involution. Any rule based on the observations must err on at least one matrix of each pair with different values. This gives an error of at least \(1/4\) without Fourier inversion or a disjointness assumption.

After forgetting matrix rank, the spectrum of \(s\) is the standard flat Walsh spectrum on an affine binary plane, a special case of the construction in \cite[preprint, Theorem~3.3(ii)]{HPWZ}. The feature used here is that the plane consists of rank-one indices with four different directions on each side.

\subsection{Minimality and classification}
\begin{proof}[Proof of Theorem~\ref{th:four}]
Construction \eqref{eq:main} gives the upper bound. Let a Boolean \(f\in\Lr\) violate \eqref{eq:cross} for every pair. Among its nonzero modes are \(A,B\) with distinct directions on both sides. Otherwise, fixing a single mode gives a cover. Then \(\rk(A+B)=2\). In the Fourier expansion of \((2f-1)^2=1\) the contribution at \(A+B\) from this pair is twice a nonzero real product. A second unordered pair \(C,D\) is required to cancel it. This pair avoids zero since \(A+B\) has rank two, and is disjoint from the first by cancellation in the additive group. Hence at least four modes occur. In case of equality,
\[
                    A+B=C+D.
\]
The common sum has rank two. Its image and row space are the two-planes spanned by the respective factors of either pair, so all four indices belong to a common \(2\times2\) block in the dual. This gives the asserted factorization by Fourier inversion.

If two indices shared an input line, their sum would have rank one with that input line. As the four sum to zero, the other pair would then share this input line or share the covector line of the sum. Either case gives a cover. The same argument applies to the covectors. Consequently all pair sums have rank two. The constant coefficient of \(2f-1\) must vanish, by looking at the coefficient of its square at any of the four indices. For the four real coefficients \(c_i\), the three pairings give \(c_i c_j=-c_k c_l\) for distinct indices. The magnitudes are equal, their squares sum to one, and their product is negative. Conversely these sign and magnitude conditions suffice by the product argument in \eqref{eq:main}.

Choose the planes in \(V,W^*\). We recall the geometry of four-point circuits on a Segre surface (cf.~\cite[author manuscript, Proposition~5.2]{Bal}) to track the scalars. Any three tensors are independent over \(K\), since combining two with nonzero coefficients gives rank two. Their span in the tensor product of the planes is the kernel of a bilinear form unique up to scale. This form is nonsingular, since a rank-one form would give a cover. Its zero pairs of lines are the graph of a projectivity between the two projective lines. Indeed, the covector direction is the kernel line of a linear functional depending linearly on the input vector. In dimension two, sending a functional to its kernel line is projective. Conversely every projectivity is obtained in this way, by using a determinant on the second plane.

There are \(|\mathrm{PGL}_2(q)|=q(q^2-1)\) projectivities, and we choose four of the \(q+1\) input lines. For fixed representatives of the four tensor lines the unique relation up to scale has all coefficients nonzero. Rescaling the tensors by those coefficients gives sum zero, with \(q-1\) common scalings. Each support gives eight sign choices. The two planes, projectivity and input lines are recovered from the support, proving \eqref{eq:counts}.
\end{proof}

\begin{cor}[Equivalence classes]\label{cor:orbit}
Under translations and independent \(K\)-linear changes of row and column bases, the minimizers are parametrized by projective equivalence classes of four-element subsets of \(\PP^1(K)\). The number of classes is
\[
             \frac{q-2+2c}{6},\qquad
             c=\begin{cases}2&e\text{ even},\\0&e\text{ odd}.\end{cases}
\]
\end{cor}
\begin{proof}
A projective equivalence on the first plane determines one on the second by the two graph projectivities. Lift the maps to linear isomorphisms and extend to the ambient spaces. Since the relation is unique up to scale, a common rescaling of one factor then aligns the four indices. Translations realize all sign changes of even parity. Indeed the first three indices are independent over \(K\), so their three trace pairings can be prescribed arbitrarily and hence so can their three absolute traces. The fourth sign is forced. Conversely the input four-set is recovered up to projectivity.

The remaining orbit count is classical~\cite{vL}. Normalize three ordered points to \(\infty,0,1\). Reordering the four points acts on the remaining parameter \(z\in K\setminus\{0,1\}\) by the six transformations generated by \(1-z\) and \(1/z\). The three involutions have no fixed points in this domain in characteristic two. Each element of order three fixes the \(c\) roots of \(z^2+z+1\), since \(3\mid q-1\) precisely for even \(e\). Averaging the fixed-point counts gives the formula.
\end{proof}

For \(q=4\) on the square of order two there are \(900\) supports and \(7\,200\) Boolean functions in a single orbit. For \(q=16\) there are three orbits. The equivalence here does not include field automorphisms.

\subsection{Optimal approximation by fixed observations}
Write \(2f-1=\frac12\sum_{i=1}^4 \sigma_i\) for any minimizer, with \(\sigma_i=\epsilon_i\chi_{x_i h_i}\) and \(\epsilon_i\in\{1,-1\}\). For fixed subspaces \(X\le V\), \(H\le W^*\), observe \(M|_X\) and all \(hM\) with \(h\in H\). Count each visible index only once, putting
\[
       I=\{i:x_i\in X\ \text{or}\ h_i\in H\},\qquad b=|I|.
\]
All errors below are probabilities under the uniform distribution on \(\mathcal M\).

\begin{prop}[Exact error]\label{prop:error}
The least error of any Boolean rule using these observations is
\[
 \begin{cases}
   1/2 & b=0,\\
   1/4 & b=1\ \text{or}\ 2,\\
   0 & b=4 .
 \end{cases}
\]
Exact recovery is possible precisely when \(X\) contains the input two-plane or \(H\) contains the covector two-plane.
\end{prop}
\begin{proof}
Unless one of the two containments holds, each side sees at most one index. For \(i\notin I\) choose \(\alpha\) vanishing on \(X\) with \(\alpha x_i=1\) and \(u\) annihilated by \(H\) with \(h_i u=1\). Translation by \(\eta u\alpha\) with \(\Tr_{K/\F_2}(\eta)=1\) balances \(\sigma_i\) on each fiber. Thus the conditional mean of \(2f-1\) is \(\frac12\sum_{i\in I}\sigma_i\). Its expected absolute value is respectively \(0,1/2,1/2,1\), using independence of two distinct signs. Choosing the majority value on each fiber gives error one half of one minus this expectation.
\end{proof}

\begin{cor}[All nearest functions]\label{cor:distance}
Every minimizer has normalized Hamming distance \(1/4\) from \(\mathcal C\). There are exactly \(4+12(2^q-2)\) distinct nearest functions in \(\mathcal C\).
\end{cor}
\begin{proof}
A single signed term \(\sigma_i\) used as the output sign attains the lower bound. If a pair of lines sees only that term, its conditional mean never vanishes and this choice is unique. To see two terms the pair must be \([x_i],[h_j]\) with \(i\ne j\). At each scalar \(c=h_j Mx_i\) a member of \(\mathcal C\) using this pair must use only one argument, by Lemma~\ref{lem:cover} and its proof. Conditional on \(c\), the two arguments are independent and uniform on their respective affine hyperplanes. The signs \(\sigma_i,\sigma_j\) are balanced there because both pairs of directions are independent. If the first argument is used, the unique optimal sign is \(\sigma_i\), and if the second is used it is \(\sigma_j\). Hence for each ordered pair one may choose \(\sigma_i\) on any subset \(S\subset K\) of levels and \(\sigma_j\) on the rest.

For nonempty proper \(S\) this representation recovers the ordered pair. Indeed, expand the output sign
\[
                 \sigma_j+\one_S(h_j Mx_i)(\sigma_i-\sigma_j).
\]
Its support lies on the two disjoint affine lines \(x_i h_i+Kx_i h_j\) and \(x_j h_j+Kx_i h_j\). Of the original four indices it contains precisely \(x_i h_i,x_j h_j\), with nonzero coefficients since \(0<|S|<q\). A nonzero frequency \(t\) of \(\one_S\) also gives the index \(x_i(h_i+t h_j)\), missed by the reversed pair \([x_j],[h_i]\). Finally the signs disagree on half of every level, so distinct subsets give distinct functions for this ordered pair. Counting the four single terms and the twelve ordered pairs proves the claim.
\end{proof}

For \(q=4\) the count is \(172\), and for \(q=8\) it is \(3\,052\). The lower bound against arbitrary Boolean rules in Proposition~\ref{prop:error} applies even if mixed incidences are allowed. The count in Corollary~\ref{cor:distance} uses the degree-one condition.

\subsection{An obstruction to extension to the Grassmann graph}
A degree-at-most-one function \(F\) on the full Grassmann graph of \(n\)-spaces in \(V\oplus W\) is a real sum of point indicators~\cite{FI}. Write \(g(M)=F(\Gamma_M)\). Fix \(U\le V\) of codimension \(j\) and \(N\le W\) of dimension \(j\). Let \(P_N:W\to W/N\) be the quotient map. For \(T:U\to W/N\) the space
\[
          Y_T=\{(v,w):v\in U,\ P_Nw=T v\}
\]
has dimension \(n\) and meets \(L\) in \(0\oplus N\).

\begin{prop}[Boundary averages]\label{prop:boundary}
There is a constant \(c_{U,N}\), independent of \(T\), such that
\begin{equation}\label{eq:boundary}
       F(Y_T)=c_{U,N}+q^j\,\E[g(M)\mid P_N M|_U=T].
\end{equation}
If \(F\) is Boolean, then for every nonzero rank-one \(A\)
\begin{equation}\label{eq:extension}
             |\wh g(A)|\le \frac{1}{2q^{\min(m,n)-1}}.
\end{equation}
\end{prop}
\begin{proof}
It suffices to check a point indicator. Points in \(L\) give a constant on the left and zero inside the expectation. For \([(x,y)]\) with \(x\notin U\), membership in \(Y_T\) is impossible and \(Mx\) is uniform given \(T\). For \(0\ne x\in U\), \(Mx\) is uniform on the \(q^j\) lifts of \(Tx\), by extending \(x\) to a basis of \(U\) and then of \(V\). The two sides then agree with zero constant.

For \(A=xh\), set \(j=\min(m,n)-1\), take \(U\) containing \(x\) and \(N\subseteq\ker h\). Now \(\chi_A(M)=\psi(\bar h T x)\) with \(\bar h\) induced on \(W/N\). The variable \(T\) is uniform. Multiply \eqref{eq:boundary} by the conjugate character and average over \(T\). The constant vanishes, and subtracting \(1/2\) from \(F(Y_T)\) bounds the absolute value of the left coefficient by \(1/2\).
\end{proof}

\begin{cor}[Separation from Grassmann restrictions]\label{cor:grass}
For every minimizer \(f\) of Theorem~\ref{th:four} and every Boolean \(F\) of degree at most one on the Grassmann graph,
\[
              \Pr[f(M)\ne F(\Gamma_M)]\ \ge\
                 \frac12-\frac1{q^{\min(m,n)-1}} .
\]
In particular no minimizer extends to such an \(F\).
\end{cor}
\begin{proof}
Each of the four correlations \(\E[\sigma_i(2g-1)]\) has magnitude at most \(q^{1-\min(m,n)}\) by \eqref{eq:extension}. Sum with weights \(1/2\) and use the sign formula for disagreement. The bound is positive for \(q\ge4\).
\end{proof}

For any \(q\), \eqref{eq:boundary} also excludes a nonconstant Boolean restriction depending only on \(P_N M|_U\) for a fixed \(j\ge1\). Its conditional means would be zero and one, forcing a difference \(q^j\) between two Boolean values.

\paragraph{Related constructions.}
On \(2\times2\) matrices the restriction of a Cameron--Liebler line class in \(\mathrm{PG}(3,q)\) gives a perfect set as discussed by Bailey et al.~\cite{BCGG}. Corollary~\ref{cor:grass} excludes this source for all our minimizers, including restrictions from the even-field families in \cite{Feng,XYZ}. The inflation construction of Bailey et al.\ for mutually orthogonal Latin squares~\cite{BCGG} can also be distinguished directly when realized on this graph. Its parts have size \(q^2\) and indicators of degree one. Each such part is a clique. Indeed the internal neighbor count is
\[
          (q^2-q-1)+\frac{(q-1)(q+1)^2-(q^2-q-1)}{q^2}=q^2-1 .
\]
After translating one vertex to zero, all remaining vertices have rank one and any two share an input kernel or an image line. Two with distinct kernels force the common image line for all. Thus each clique of this size is a whole event \(Mx=y\) or \(hM=z\). Disjoint events of the same type must have a common direction, and disjoint mixed events are nonincident. A union of the parts therefore belongs to \(\mathcal C\).

\section{Sharp ratios over every finite field}\label{sec:ratio}
The test below uses an induced \(K_{q+1,q+1}\) in the bilinear forms graph. For a related eigenfunction construction over prime fields see \cite[\S3]{Sot}.

\begin{lemma}\label{lem:test}
If \(f\notin\Lr\) is real valued, there are two disjoint sets \(\mathcal A,\mathcal B\) of \(q+1\) matrices each such that the functional
\[
                T(g)=\sum_{M\in\mathcal A}g(M)-\sum_{M\in\mathcal B}g(M)
\]
vanishes on \(\Lr\) and \(T(f)\ne0\).
\end{lemma}
\begin{proof}
First work on \(\Mat_2(K)\), identifying the two-dimensional space with \(K'=\F_{q^2}\). For \(U=\{u\in K'^\times:u^{q+1}=1\}\) use
\[
           \mathcal A=\{x\mapsto ux:u\in U\},\qquad
           \mathcal B=\{x\mapsto ux^q:u\in U\}.
\]
By cyclicity, \(|U|=q+1\). The parts are disjoint since Frobenius fixes \(1\) but is not the identity. For \(x\ne0\) the evaluations agree as multisets since \(x^{q-1}\in U\). Thus \(T\) kills \(\Lr\). Within each part differences of distinct maps are invertible. Across parts the nonzero kernel vectors satisfy \(x^{q-1}=u/v\), with \(q-1\) solutions.

The nonzero signed indicator has Fourier support in rank two. Its translates and changes of bases span this layer over \(\C\), since character-weighted averages of translates isolate individual modes and the changes of bases are transitive on invertible indices. Hence some transformed test detects \(f\) on this square whenever \(f\notin\Lr\).

In general take an active index \(A\) of rank at least two. Extend two vectors of \(W\) with independent images and their images to bases. The character restricts to an invertible mode on the first \(2\times2\) square. Some fixing of the other entries retains this mode, or else summing first over the square would give \(\wh f(A)=0\). A test there annihilates every restriction of \(\Lr\).
\end{proof}

\begin{proof}[Proof of the first assertion of Theorem~\ref{th:ratios}]
Apply the test to \(J\). Then \(\lambda=T(H)/T(J)\), a ratio of two nonzero integers of magnitude at most \(q+1\). For the converse use two columns and at least two rows. For a nonempty \(S\subseteq\PP(K^2)\), put
\begin{equation}\label{eq:subsets}
 H_S(X)=1-\sum_{[x]\in S}\one_{\{Xx=0\}}+|S|\dlt(X).
\end{equation}
Away from zero the kernel contains at most one projective point, and at zero this function is one. Every unnormalized coefficient of rank two is \(|S|\). Thus \(H_S-(|S|/|T|)H_T\in\Lr\) for any two nonempty subsets \(S,T\). Pull back to the required size. Complementing just one function changes the sign of the ratio.
\end{proof}

\subsection{Fixing one member of the pair}
For the full set \(S\) in \eqref{eq:subsets}, \(H_S=\ev\). Thus every listed ratio for \(\min(d,k)=2\) is attained, using transposition if necessary. Conversely translate to the center of the prescribed block and restrict to a free square of order two, setting all other entries of the block to zero. Complementing either function as necessary we may take \(J=\ev\) and \(\lambda>0\). There is a test of Lemma~\ref{lem:test} whose positive part contains zero. By \eqref{eq:toy} it has \(T(J)=q+1\). This forces \(\lambda\in\{1,\ldots,q+1\}/(q+1)\), even for a larger prescribed block.

\begin{lemma}[Order-three identity]\label{lem:inv}
Let \(J=\ev\) on \(\Mat_3(K)\). If \(G\in\Lr\) and \(\dd(GJ)\le2\), then
\begin{equation}\label{eq:inv}
                    G(X)=-q^{-2}G(0)\qquad(X\in\GL_3(K)).
\end{equation}
\end{lemma}
\begin{proof}
For ranks \(0,1,2,3\) the kernel counts are \(q^2+q+1,q+1,1,0\). Hence
\[
           n_0-J=(q+1)\big(q\dlt+\one_{\{\rk M=1\}}\big).
\]
To sum a character over rank-one matrices, group them by their image lines. A line annihilated by the index contributes \(q^3-1\), and any other line contributes \(-1\). With \(Q=q+1\) and \(c=q^2+1\) it follows that
\[
 q^9\wh J(B)=
   \begin{cases}
     Q(c-q^3),&\rk B=2,\\
     Qc,&\rk B=3.
   \end{cases}
\]
Put \(g_A=\wh G(A)\) and fix \(B\) invertible. In the convolution for \(\wh{GJ}(B)=0\), the rank of \(B-A\) for \(A=xh\) drops precisely when \(hB^{-1}x=1\), by the rank-one determinant formula. Using \(\sum_A g_A=G(0)\) gives
\[
     \sum_{\substack{A=xh,\ \rk A=1\\hB^{-1}x=1}}g_A=\frac{c}{q^3}G(0).
\]
Each index is counted once. Replacing \(B\) by \(tB\) gives the same sum for \(hB^{-1}x=t\) for every \(t\in K^\times\). Fourier inversion at \(B^{-1}\) now gives
\[
 G(B^{-1})=G(0)+\frac{c}{q^3}G(0)\sum_{t\ne0}(\psi(t)-1)
           =(1-c/q^2)G(0).
 \qedhere
\]
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:ratios}]
If both block dimensions are at least three, restrict in the same way to order three. With \(J=\ev\), \(0<\lambda\le1\), set \(G=(2H-1)-\lambda(2J-1)\). Then
\[
                    2\lambda G(2J-1)=1-\lambda^2-G^2.
\]
Thus \(G\) satisfies Lemma~\ref{lem:inv}. Since \(J(0)=1\) and \(J(X)=0\) for \(X\) invertible, writing \(\epsilon_Y=2H(Y)-1\) gives
\[
            (q^2-1)\lambda=-\epsilon_0-q^2\epsilon_X .
\]
The only positive possibilities are \(1\) and \((q^2+1)/(q^2-1)>1\). Equality at one is realized by \(H=J\).
\end{proof}

\section{The spectrum of rank parity}\label{sec:spectrum}
Work on the block itself, with \(k\ge d\), transposing if necessary. We compute the precise divisibility of the Fourier numerators, in particular at rank two over \(\F_4\).

\begin{prop}\label{prop:val}
Let \(r=\rk A\ge1\) on the dual of the \(k\times d\) block over \(K\). Then
\begin{equation}\label{eq:spectrum}
 q^{kd}\wh{\ev}(A)=
 \sum_{j=r}^d(-1)^{d+j}\gb{d-r}{j-r}{q}q^{k(d-j)}
                      \prod_{i=1}^{j-1}(1+q^i).
\end{equation}
This integer is nonzero. For every prime \(\ell\ge5\) dividing \(q+1\), writing \(v_\ell\) for the \(\ell\)-adic valuation,
\begin{equation}\label{eq:v5}
 v_\ell\big(q^{kd}\wh{\ev}(A)\big)=\sum_{i=1}^{r-1}v_\ell(1+q^i).
\end{equation}
\end{prop}
\begin{proof}
For \(t\ge0\), the polynomial identity
\[
             z^t=\sum_{j=0}^t\gb{t}{j}{q}\prod_{i=0}^{j-1}(z-q^i)
\]
follows by counting maps \(K^t\to K^s\) by rank at \(z=q^s\), first choosing the kernel and then an injection. Evaluate at \(-1\) with \(t=\dim\ker X\). Since \(2\ev(X)-1=(-1)^d(-1)^t\), the term of index \(j\) counts the \(j\)-spaces \(U\subseteq\ker X\). Summing the character over \(X|_U=0\) gives \(q^{k(d-j)}\) if \(\im A\subseteq U\) and zero otherwise. This proves \eqref{eq:spectrum}. Only the last term survives modulo the characteristic of \(K\), and it is one there.

Divide by \(\prod_{i=1}^{r-1}(1+q^i)\). Since \(q\equiv-1\pmod\ell\), for odd \(r\) all terms after the first vanish modulo \(\ell\). If \(r\) is even and \(r<d\), at most the first two survive, because \(1+q^{r+1}\equiv0\pmod\ell\). Up to a unit their sum is
\[
 q^k-(1+q^r)\gb{d-r}{1}{q}
 \equiv (-1)^k-2\,\one_{\{d-r\ {\rm odd}\}}\not\equiv0\pmod\ell .
\]
Here the possible values are \(1,-1,-3\) modulo \(\ell\). The case \(r=d\) has just one term. This gives \eqref{eq:v5}.
\end{proof}

In particular the real degree is \(\min(d,k)\), and a rank-two numerator for \(q=4\) is divisible by five exactly once. For example, on a square of order three the numerators at ranks \(1,2,3\) are \(2581,-235,85\). For \(q=4\) the valuation also depends only on the rank for nonconstant active modes of any pullback in \eqref{eq:block}, since the normalized coefficients change only by signs and the extra powers of four are units.

\subsection{The profiles modulo five}
From now on \(K=\F_4=\{0,1,\omega,\omega^2\}\), where \(\omega^2=1+\omega\). Write \([u]\) for a function modulo additive constants. Centering chooses a unique representative. For nullity \(t\), the number \(1+4+\cdots+4^{t-1}\) is \(1\) modulo five for \(t\) odd and \(0\) for \(t\) even. Consequently \(\ev\circ B\) belongs to \(\Lf\) and its profiles in \eqref{eq:profile} satisfy
\begin{equation}\label{eq:sig}
 [J_x]=
 \begin{cases}
  [\,\epsilon\one_{\{Py=Cx\}}\,],&[x]\in\PP(D),\\
  0,&[x]\notin\PP(D),
 \end{cases}
 \qquad \epsilon=(-1)^{d+1}.
\end{equation}
Complementation reverses \(\epsilon\). A nonzero class of this form determines the sign and the coset. Indeed, two proper affine subspaces of \(W\) cannot cover \(W\), so any constant difference must vanish. We recover \(D\) from the active lines, \(N\) from the direction of a coset and \(C\) from the cosets. This proves uniqueness in Theorem~\ref{th:class}. More generally two nonconstant Boolean functions in \(\Lf\) with identical profiles coincide, since no nonzero additive shift preserves \(\{0,1\}\) in \(\F_5\).

\section{The local classification}\label{sec:local}
Write \(W=W'\oplus L\) and \(M=(A,Z)\) in row blocks. For a function \(J\), let \(J_Z(A)=J(A,Z)\). By \eqref{eq:profile}, if \(J\) has degree at most one then
\begin{equation}\label{eq:compat}
           (J_Z)_x=(J_{Z'})_x\qquad\text{whenever }Zx=Z'x .
\end{equation}
Indeed, with \(Z\) fixed, the summand at \([x]\) is centered in \(Ax\) and depends otherwise only on \(Zx\). When \(L=K\) the converse holds for a full family of slices of degree at most one satisfying \eqref{eq:compat}. Each centered summand then has the form \(g_x(Ax,Zx)\), and the remaining slice means are a function of one row, automatically of degree at most one. These arguments work over both coefficient fields.

\begin{lemma}[Finite base]\label{lem:base}
On \(\Mat_2(K)\) the following statements hold.
\begin{enumerate}
\item Every Boolean member of \(\Lf\setminus\Lr\) is a translate of \(\ev\) or its complement.
\item If a Boolean member of \(\Lr\) has \([J_x]=[\pm\one_{\{y=b\}}]\) modulo five, then it is \(\one_{\{Mx=b\}}\) for the plus sign and its complement for the minus sign.
\end{enumerate}
\end{lemma}
\begin{proof}[Proof by finite enumeration]
We give the reduction and search counts here. Appendix~\ref{sec:code} includes the complete executable check. Write the two rows as \(T,r\in K^2\) and use the mask \(S_r=\{T:J(T,r)=1\}\). For a direction represented by \(p\ne0\), let \(c_p(S)\) be the counts on the three lines \(\det(T,p)=a\), \(a\in K^\times\), with the count on \(\det(T,p)=0\) subtracted from each. Use the same representative and order for both masks in a comparison. The necessary and sufficient test is
\begin{equation}\label{eq:test}
          c_p(S_r)=c_p(S_s),\qquad [p]=[r-s],\quad r\ne s.
\end{equation}
Equality is integral over \(\R\) and taken modulo five over \(\F_5\). For the unique input line killed by \(r-s\), conditioning on \(Tx\) averages over these four parallel lines. Centering removes the common additive constant. This is exactly \eqref{eq:compat}, and single rows have degree at most one.

In part 1 some pair passes the modular test and fails the integral one. Translate \(r\) and change coordinates simultaneously on both rows to make this pair \(0,(1,0)\). We may act affinely on \(T\) preserving the direction of \((1,0)\), using the same linear part on \(r\) followed by a scalar restoring \((1,0)\). All operations preserve both tests and the class of translated or complemented parities. It suffices to take one mask at \(r=0\) per orbit of this action.

In part 2 use a basis change and transpose so that the specified observation is the second row \(r\), and translate its marked value to zero. Integral equality in \eqref{eq:test} forces all sizes \(|S_r|\) to be congruent modulo four. The fifteen unmarked sizes also agree modulo five, so they are equal in \([0,16]\). Since the conditional means are \(|S_r|/16\) with \(16\equiv1\pmod5\), the signed jump at zero is divisible by four and congruent to \(1\) or \(-1\) modulo five. Its magnitude is four or sixteen. A jump of sixteen gives the claimed function immediately. For a jump of four, complement if needed to make it positive. The full affine group can now be used on \(T\), with its linear part on \(r\).

Encode \(0,1,\omega,\omega^2\) by \(0,1,2,3\) and a pair by \(4a+b\). Assign masks in row order \(0,4,1,6,9,10\), followed by the remaining labels in increasing order. For each new row use one earlier row per direction from it. All earlier rows on that line already agree in that direction, by \eqref{eq:test}. The search tries every mask with the required triples, imposing the integral discrepancy on the first pair in part 1 and the prescribed sizes in part 2. Thus the search is exhaustive by induction on the prefix length. The numbers of prefixes are
\[
\begin{array}{crrrrrr}
 \toprule
 \text{length}&1&2&3&4&5&6\\ \midrule
 \text{part 1}&197&20\,114&75\,256&4\,038&106&10\\
 \text{part 2}&77&12\,313&52\,260&103\,860&65\,256&0\\ \bottomrule
\end{array}
\]
Part 1 has ten prefixes at every length from six through sixteen. Every final table is compared with the list of the \(512\) functions obtained by translation and complementation. All belong to the list. Part 2 ends at length six. This proves both assertions.
\end{proof}

\subsection{Adding rows to a square}
\begin{lemma}\label{lem:one}
Let \(J\in\Lf\) be Boolean on \(3\times2\) matrices \((A,z)\) with \(J_0(A)=\ev(A)\). Either
\[
 J(A,z)=\ev(A-u z)\quad\text{for one }u\in K^2,
 \qquad\text{or}\qquad
 J(A,z)=\ev\!\begin{pmatrix}A\\z\end{pmatrix}.
\]
\end{lemma}
\begin{proof}
For \(z\ne0\) the point \([x]=\ker z\) has the class \([-\one_{\{Ax=0\}}]\) by \eqref{eq:sig} and \eqref{eq:compat}. If \(J_z\in\Lr\), Lemma~\ref{lem:base} gives \(J_z=1-\one_{\{Ax=0\}}\), the parity of the stacked matrix because its rank is \(1+\rk(A|_{\ker z})\). Otherwise the same lemma gives \(\ev(A-u_z z)\). Indeed the sign is fixed and its center kills \(\ker z\).

For independent \(z,z'\) choose \(y\) with \(zy=z'y=1\). The profile at \([y]\) is zero in the first case and nonzero in the second. Compatibility forces the same case for the two rows, and in the second case also \(u_z=u_{z'}\). Proportional nonzero rows can be linked through a third one independent of both.
\end{proof}

\begin{lemma}\label{lem:vanish}
A function of degree at most one on a matrix space over \(K\) that vanishes on matrices of ranks zero and one vanishes everywhere. This holds over both coefficient fields.
\end{lemma}
\begin{proof}
Shift the summands in \eqref{eq:profile} to vanish at zero. The free constant then vanishes too. At \(M=y a\), subtract the mean over forms \(a\) satisfying \(ax=0\) from that over \(ax=1\). The values of \(a\) on every other projective representative are uniform under both conditions. This isolates the shifted summand at \(y\) in direction \([x]\), so it is zero.
\end{proof}

\begin{prop}\label{prop:two}
Theorem~\ref{th:class} holds when \(\min(m,n)=2\).
\end{prop}
\begin{proof}
By transposition it suffices to take \(n=2\). Choose a square restriction outside \(\Lr\) as in Lemma~\ref{lem:test}. Write \(W=K^2\oplus L\). By Lemma~\ref{lem:base}, after translating and possibly complementing we have \(J(A,0)=\ev(A)\), with \(A\) square and \(Z:K^2\to L\) the remaining block.

For each nonzero \(v\in L\), apply Lemma~\ref{lem:one} to \(Z=vz\). Let \(L_0\) consist of zero and the \(v\) giving the first formula, with vector \(u_v\). Put \(u_0=0\). The two cases have different profiles, and \(u_v\) is unique by \eqref{eq:sig}. Scaling shows that \(tv\in L_0\) and \(u_{tv}=tu_v\) for \(v\in L_0\), \(t\in K\). For any \(Z\) and any \(x\ne0\), compare with \((Zx)z\) for a form satisfying \(zx=1\). By \eqref{eq:compat},
\begin{equation}\label{eq:L0}
 [(J_Z)_x]=
 \begin{cases}
 [-\one_{\{Ax=u_{Zx}\}}],& Zx\in L_0,\\
 0,&Zx\notin L_0 .
 \end{cases}
\end{equation}
Indeed, in the second case only the line \(\ker z\) is active on that slice.

For \(v,w\in L_0\) choose \(Z\) with columns \(v,w\). Two distinct point profiles are present. By both parts of Lemma~\ref{lem:base} this forces a translate of \(\ev\), whose center is linear. Applying \eqref{eq:L0} to the sum of the basis vectors gives \(v+w\in L_0\) and \(u_{v+w}=u_v+u_w\). Thus \(L_0\) is a subspace and \(u\) extends to a linear map \(B:L\to K^2\).

Let \(\pi:L\to L/L_0\) be the quotient. The candidate
\[
                    \ev\!\begin{pmatrix}A-BZ\\ \pi Z\end{pmatrix}
\]
has precisely the profiles \eqref{eq:L0}. It agrees with \(J\) for \(\rk Z\le1\). For \(Z=vz\) with \(v\notin L_0\), the lower block recovers \(z\) and permits elimination of \(BZ\), and for \(v\in L_0\) only the shifted square remains. The difference modulo five depends only on \(Z\), by equality of the profiles in \(A\). It has degree at most one in \(Z\), by setting \(A=0\). Lemma~\ref{lem:vanish} gives zero everywhere. The Boolean values therefore agree as integers. The map \((a,v)\mapsto(a-Bv,\pi v)\) is surjective, so the candidate has the required form after identifying its target with the canonical quotient.
\end{proof}

\section{Propagation to arbitrary dimensions}\label{sec:ind}
The delicate point in adding a row is that some of the new slices might have real degree one. A conditional average over a hyperplane detects precisely the obstruction needed here.

\begin{lemma}\label{lem:gap}
Suppose \(f\in\Lr\) is Boolean on \(\Hom(V,W')\), \(L=\ker\ell\) is a hyperplane in \(V\), and
\[
                   g(X)=\E[f(A)\mid A|_L=X].
\]
The reduction of \(g\) modulo five cannot agree up to a constant with either choice in \eqref{eq:block} on \(\Hom(L,W')\), with both block dimensions at least two.
\end{lemma}
\begin{proof}
Averaging retains just the terms in \eqref{eq:profile} indexed by lines in \(L\), together with the mean. Thus \(g\) has real degree at most one and values in \([0,1]\). For a rank-one increment \(R=u p\) on \(L\), extend \(p\) arbitrarily to \(V\), and set \(D_t=u(p+t\ell)\). With \(\Delta_D f(A)=f(A+D)-f(A)\), we claim
\begin{equation}\label{eq:diff}
 \Delta_{D_0}\Delta_{D_1}\Delta_{D_\omega} f(A)
                  =4\Delta_R g(A|_L).
\end{equation}
For a mode \(xh\) with \(x\notin L\), the multipliers before differencing are \(\psi(h(u)(p(x)+t\ell(x)))\). They are all \(1\) if \(h(u)=0\), and otherwise exactly two of the four signs are positive. Thus at least one of the three differences kills this mode. For \(x\in L\) the increments agree on the mode, and in characteristic two translation by \(R\) squares to the identity, so \(\Delta_R^3=4\Delta_R\).

It follows that \(4\Delta_Rg\) is an integer in \([-4,4]\). In particular adjacent values congruent modulo five coincide. If the asserted agreement held, restrict the proposed block to a square of order two about its center, with all other entries in the block zero. This can be done preserving rank-one steps by choosing a projection onto two domain coordinates and a linear lift of two independent target vectors.

On this square all rank-one matrices are connected by rank-one steps, since one can change one factor at a time. Invertible matrices are connected by elementary row operations, each nontrivial step having rank-one difference. Hence the restricted \(g\) is constant on each of the three ranks. Such a function is \(a+b n_0+c\dlt\), and its real degree forces \(c=0\) by the invertible modes. Adjacent matrices of ranks one and two have different residues, so \(4b\) is a nonzero integer. The gap between ranks zero and two is \(5|b|\ge5/4\), contradicting \(0\le g\le1\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:class}]
It remains to show that every exception has form \eqref{eq:block}. Use Proposition~\ref{prop:two} as the base and induct on \(m\), simultaneously for all \(n\). Assume \(m,n\ge3\). Choose \(W=W'\oplus K\) so that an active real index of rank at least two retains rank at least two on \(W'\). Partial Fourier summation as in Lemma~\ref{lem:test} gives an exceptional slice \(J_z(A)\). Among all exceptional slices for this splitting choose one with the largest active domain dimension \(d\), and translate its row parameter to zero. Write \(D,P,C\) for its data, where \(P\) is a quotient of \(W'\).

\smallskip\noindent\emph{Propagation.}
For \(z\ne0\) put \(E_z=D\cap\ker z\). If \(\dim E_z\ge2\) then \(J_z\) is exceptional. In fact, by \eqref{eq:compat} its profiles on \(\ker z\) agree modulo five with those of \(J_0\). Were \(J_z\) of real degree at most one, the average in Lemma~\ref{lem:gap} would retain exactly these profiles. By \eqref{eq:sig} these are the profiles of a parity on \(E_z\) with quotient \(P\) and center \(C|_{E_z}\), choosing the complement to match the sign. This contradicts that lemma.

\smallskip\noindent\emph{Reduction to \(D\).}
If \(z|_D=0\), the preceding argument forces the active domain of \(J_z\) to contain \(D\). Maximality gives equality. All profiles then agree with \(J_0\), so \(J_z=J_0\). For any \(x\notin D\) and arbitrary \(z\), choose \(z'\) killing \(D\) with \(z'x=zx\). Equation~\eqref{eq:compat} now shows that the profile of \(J_z\) at \([x]\) vanishes. Thus each slice depends only on \(A|_D\). Two rows agreeing on \(D\) give identical profiles, and at least one is nonzero since \(\dim E_z\ge1\). Their Boolean tables coincide. This proves factorization through \(M|_D\). The smaller function still lies outside \(\Lr\), since a pullback preserves degree, and belongs to \(\Lf\) by restriction along a linear splitting of \(V\).

We may therefore suppose \(V=D\). If \(d=2\), Proposition~\ref{prop:two} applies. If \(d\ge3\), propagation makes every slice exceptional. By induction the domain of each \(J_z\) for \(z\ne0\) is \(V\) or \(\ker z\), since it contains \(\ker z\). The shared profiles determine the same quotient \(P\), the same profile sign and the same center on \(\ker z\). We distinguish two cases.

\smallskip\noindent\emph{Two or more slices have full domain.}
Take \(0,z_1\) with full domain. Each \(z\notin Kz_1\) sees both \(\ker z\) and \(\ker(z-z_1)\) in its domain. These distinct hyperplanes span \(V\). Using any such \(z\) in place of \(z_1\) gives full domain also on \(Kz_1\). Writing \(C_z\) for the centers, we have \(C_z=C+u_z z\) for \(z\ne0\). Comparing at a vector on which two independent forms both take value \(1\) gives equality of the two \(u_z\)'s. An intermediate independent form handles proportional rows. Thus the desired block is \(PA-u z-C\) with \(u\) common.

\smallskip\noindent\emph{Only the zero row has full domain.}
Every other domain is \(\ker z\) with center \(C|_{\ker z}\). Take the block
\[
                        \begin{pmatrix}PA-C\\ z\end{pmatrix}.
\]
On each slice, its kernel points are exactly those of \(PA-C\) on \(\ker z\). The profiles in \(A\) therefore have the common sign in \eqref{eq:sig}, choosing the global complement according to \(J_0\). Each slice is nonconstant, so these profiles determine it. In both cases the output map is surjective. Restoring the restriction to \(D\), the original bases and translation gives \eqref{eq:block}.
\end{proof}

\begin{cor}\label{cor:number}
The number of Boolean functions in \(\Lf\setminus\Lr\) on \(m\times n\) matrices is
\[
             2\sum_{d=2}^n\sum_{k=2}^m
                   \gb{n}{d}{4}\gb{m}{k}{4}\,4^{dk}.
\]
There are \(1\,094\,144\) in order three, of which \(524\,288\) have real degree three. If all real Fourier numerators of ranks at least two of a Boolean function are divisible by \(25\), it belongs to \(\Lr\).
\end{cor}
\begin{proof}
Choose \(D,N,C\) and the sign. Uniqueness prevents double counting. For the last claim reduction modulo five first gives membership in \(\Lf\), and any exception has a rank-two numerator of valuation exactly one by Proposition~\ref{prop:val}.
\end{proof}

\section{Consequences for slices and binary matrices}\label{sec:app}
\subsection{Compatibility of two-row slices}
Consider a Boolean \(J\in\Lf\) with three rows \((T,r,z)\), where \(T,r,z\in V^*\). Say that \(s\in V^*\) is a center of \(J_z\) if
\[
             J_z(T+t(r-s),r)=J_z(T,r)\quad(T,r\in V^*,\ t\in K).
\]
Call a slice full if the union over \(r\) of the nonzero Fourier supports in \(T\), computed modulo five with modes \(\psi(Tx)\), spans \(V\).

\begin{prop}\label{prop:center}
If any slice has no center, \(\dd J\le2\). If two distinct full slices have no center, \(J\in\Lr\). For \(n=3\) exactly \(75\,776\) exceptional functions have a slice without a center.
\end{prop}
\begin{proof}
Assume \(J\) exceptional. If the quotient map in \eqref{eq:block} has rank two on the first two output coordinates, every slice has a center. For \(k=2\) absorb the last row into the two translated rows using an invertible output change. For \(k=3\) remove the output isomorphism. In both cases extend the translation in the second row from \(D\) to \(V\). The displayed change of \(T\) then acts by a row operation.

The remaining possibility is \(k=2\) with rank one on those coordinates. In suitable coordinates the block has rows
\[
             (\alpha T+\gamma r-b,\ z-s)|_D .
\]
When \(\alpha=0\) every slice is independent of \(T\). Otherwise put \(E_z=D\cap\ker(z-s)\), of dimension at least one. Up to complement the slice tests whether \((\alpha T+\gamma r-b)|_{E_z}=0\). Its active span in \(T\) is \(E_z\), since the indicator of a restriction fiber has every frequency there with nonzero coefficient. No center \(c\) works, since we can take \(r-c\) nonzero on \(E_z\) and choose \(T\) satisfying the test. The span can be full only for \(D=V\) and \(z=s\). The real degree is two.

For \(n=3\), the kernel of the quotient in the last case is a line in the first two output coordinates other than the first coordinate axis. There are four choices, giving \(2\cdot4(21\cdot4^4+4^6)=75\,776\) by uniqueness. The parity of the pair \((T,z)\) shows why a single full slice without a center does not suffice.
\end{proof}

\subsection{What the weight five permits}
\begin{cor}\label{cor:five}
Suppose \(a,b\) are coprime positive integers with \(5\mid a\) and \(H,J\) are Boolean on a matrix space over \(\F_4\). If \(aH-bJ\in\Lr\), then either both functions lie in \(\Lr\), or
\[
         a=5,\quad 1\le b\le4,\quad J\text{ is as in \eqref{eq:block}},
         \quad \min(d,k)=2,\quad \dd H=\dd J=2.
\]
Every such \(J\) admits a Boolean \(H\) for each of the four values of \(b\).
\end{cor}
\begin{proof}
If one function lies outside \(\Lr\), so does the other. Theorem~\ref{th:ratios} gives the bounds on the weights. Reduction modulo five gives \(J\in\Lf\). Theorems~\ref{th:class} and~\ref{th:ratios} force the smaller block dimension to be two and give existence. All coefficients above rank one are proportional.
\end{proof}

We give a dimension consequence for a particular construction motivated by binary measurements~\cite{Pez}. Fix \(U=K^t\) with \(t\ge1\) and a nonempty collection \(\mathcal S\subseteq\Hom(V,U)\). For a real function \(g\) form the matrix
\[
  \mathsf T_g((M,Z),L)=g(M+ZL),
  \qquad M:V\to W,\quad Z:U\to W,\quad L\in\mathcal S,
\]
with all row parameters allowed. When \(F=5H-bJ\), one has \(\mathsf T_H x+\mathsf T_J y=\mathsf T_H(x+(5/b)y)-b^{-1}\mathsf T_F y\). Thus the number of row dimensions supplied by \(H\) in addition to the residual matrix matters for separating the two terms.

\begin{prop}\label{prop:gain}
Assume the second case of Corollary~\ref{cor:five}. Let \(R\) be the real row space of \(\mathsf T_F\) with constants adjoined, \(r=\dim R\), and put \(S=R+\operatorname{row}_{\R}\mathsf T_H\). Then
\begin{equation}\label{eq:gain}
 \dim S-r\le\binom{r-1}{2}.
\end{equation}
For all columns \(\mathcal S=\Hom(V,U)\) one has the exact increment
\[
             \dim S-r=\gb{d}{2}{4}(4^t-1)(4^t-4).
\]
\end{prop}
\begin{proof}
For \(Y:U\to V\) write \(v_Y(L)=\psi(\tr(YL))\). Fourier expansion and extraction in \(M\), with \(Z\) fixed, give
\begin{equation}\label{eq:extract}
  \operatorname{row}_{\R}\mathsf T_g
        =\operatorname{span}_{\R}\{v_{AZ}:\wh g(A)\ne0,\ Z:U\to W\}.
\end{equation}
Each line of \(D\) is the image of an active rank-one index of \(F\), since \(F\equiv-bJ\pmod5\) and \eqref{eq:sig} is nonzero on each such line. Hence every \(v_Y\) for \(Y\) of rank one with image in \(D\) is in \(R\). A rank-one index of \(H\) with image outside \(D\) is already active in \(F\), since \(J\) has no such mode.

At rank two, the active indices of \(H\) are exactly those of \(J\). By Proposition~\ref{prop:val} they run through all rank-two maps from \(W/N\) into \(D\), extended by the quotient and inclusion. Every two-plane in \(D\) occurs as an image. Therefore \(S\) is \(R\) plus the span of the family
\[
             v_Y,\qquad \rk Y=2,\quad\im Y\subseteq D .
\]
Indeed \(Y\) with image in \(\im A\) factors as \(AZ\) by a linear section. Each such \(Y\) is a sum of two rank-one maps into \(D\), so its character is a product of two elements of \(R\). By \eqref{eq:extract}, \(R\) has a basis consisting of the constant one and \(r-1\) sign characters. Modulo \(R\), only products of two distinct nonconstant basis elements contribute, proving \eqref{eq:gain}.

On the full column set, different characters are independent, and \(R\) uses only indices of ranks at most one. Count the new characters by their image plane and a surjection from \(U\) onto it. When \(t=1\) there is no such surjection, as the formula also shows.
\end{proof}

For example, take \(n=m=2\), \(J=\ev\), and \(H=H_S\) from \eqref{eq:subsets} with \(|S|=b\). On all columns \(r=1+5(4^t-1)\) and the increment is \((4^t-1)(4^t-4)\). Thus the quadratic order is attained. Proposition~\ref{prop:gain} uses the availability of all row parameters in \eqref{eq:extract}. Its bound applies to the exceptional case of this translation construction. The general growth problem for binary measurements at weight five remains open.

\clearpage
\appendix
\section{Reproducible finite check}\label{sec:code}
\noindent The single Python 3.10+ program below uses only the standard library. Copy the verbatim block from the \LaTeX\ source and run with assertions enabled. Its two output lists are the prefix counts in Lemma~\ref{lem:base}. The first ends in eleven consecutive tens.
\begingroup\fontsize{9.4}{9.6}\selectfont
\begin{verbatim}
from itertools import product
K, U, masks = range(4), range(16), range(65536)
def mul(a,b):
    return 0 if a*b == 0 else 1+(a+b-2)%3
def scale(a,x):
    return 4*mul(a,x//4)+mul(a,x%4)
def det(x,y):
    return mul(x//4,y%4) ^ mul(y//4,x%4)
D = [4,5,6,7,1]
line = {scale(a,d):d for d in D for a in (1,2,3)}
order = [0,4,1,6,9,10]
order += [i for i in U if i not in order]
def reps(fix):
    seen = set()
    for b in masks:
        if b in seen: continue
        yield b
        for u,v in product(U,repeat=2):
            if not det(u,v) or (fix and u%4): continue
            S = [scale(i//4,u)^scale(i%4,v) for i in U if b>>i&1]
            for t in U: seen.add(sum(1<<(j^t) for j in S))
    assert len(seen)==65536
raw = {}
for d in D:
    L = [sum(1<<j for j in U if det(j,d)==a) for a in K]
    raw[d] = [tuple((b&h).bit_count()-(b&L[0]).bit_count()
                    for h in L[1:]) for b in masks]
parity = {tuple(c ^ sum(1<<j for j in U
                        if det(j^a,r^b) or (j==a and r==b))
                for r in order)
          for a,b,c in product(U,U,(0,65535))}
assert len(parity)==512
def run(mod):
    tag = raw
    if mod:
        tag = {d:[tuple(x%5 for x in t) for t in raw[d]] for d in D}
    end = 16 if mod else 6
    tab, req, count = {}, {}, [0]*(end+1)
    for i in range(1,end):
        s = {line[order[i]^order[j]]:j for j in range(i)}
        dirs = tuple(sorted(s))
        req[i] = dirs, [s[d] for d in dirs]
        if dirs in tab: continue
        tab[dirs] = {}
        for b in masks:
            key = tuple(tag[d][b] for d in dirs)
            if not mod: key += (b.bit_count(),)
            tab[dirs].setdefault(key,[]).append(b)
    def visit(p):
        i = len(p)
        count[i] += 1
        if i==end:
            assert mod and tuple(p) in parity
            return
        dirs, js = req[i]
        key = tuple(tag[d][p[j]] for d,j in zip(dirs,js))
        if not mod: key += (p[0].bit_count()-4,)
        for b in tab[dirs].get(key,()):
            if mod and i==1 and raw[4][b]==raw[4][p[0]]: continue
            visit(p+[b])
    for b in reps(mod): visit([b])
    print(count[1:])
if not __debug__: raise RuntimeError("Enable assertions")
run(True)
run(False)
\end{verbatim}
\endgroup
\end{document}